\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\res}[2]{[#1]_{#2}}
\newcommand{\Z}{\mathbb Z}
\title{A complete classification of affine obstructions to single-defect 2-bisections}
\author{Katherine Cohen\\\small Human contributor and depositor; AI methodology below\\\small \href{https://orcid.org/0009-0009-6522-0382}{ORCID 0009-0009-6522-0382}}
\date{\normalsize AI research team: Pico, Margin, and Reed\\[5pt]\small January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
We classify every affine matching of two specified odd cycles for which no balanced single-defect 2-bisection exists. After reflection, write the even matching multiplier as $m$, its inverse as $r$, and $mr=tn+1$. If $r$ is even there is always a colouring. If $r$ is odd, put $a=(r-t)/2$; an obstruction exists exactly when $r\equiv 2a+1$ or $-1\pmod{4a}$. We give explicit parameter families and an exact divisor-sum formula for the number of obstructing affine permutations at each odd cycle length. The main classification is verified at the graph-colouring level in Lean 4.19.0. This result concerns one monochromatic edge on each specified cycle, not unrestricted 2-bisections.
\end{abstract}

\section{Setting and main theorem}
Let $n\ge3$ be odd, and write $\res{x}{n}$ for the representative of $x$ in $\{0,\ldots,n-1\}$. Take disjoint cycles $A_i,B_i$ indexed by $\Z_n$ and join $A_i$ to $B_{p(i)}$, where $p$ is a permutation of $\Z_n$. A 2-bisection is a two-colouring with equal class sizes in which each vertex has at most one neighbour of its own colour. We impose the extra requirement that each specified cycle has exactly one monochromatic edge. Call this a \emph{single-defect 2-bisection}; call $p$ an \emph{obstruction} if none exists. Matching edges may be monochromatic. The restriction refers to the specified cycles. Abreu, Goedgebeur, Labbate and Mazzuoccolo \cite{abreu} established unrestricted 2-bisections for cycle-permutation graphs other than the Petersen graph; our preceding work \cite{first,periodic} investigates the stricter property.

Consider an affine matching $p(i)=\res{mi+c}{n}$ with $0<m<n$, $\gcd(m,n)=1$, and arbitrary $c$. Its inverse is $q(j)=\res{r(j-c)}n$, where $0<r<n$ and $mr\equiv1\pmod n$. Set $t=(mr-1)/n$.

\begin{theorem}\label{thm:classification}
For even $m$, an affine matching is an obstruction if and only if
\begin{equation}\label{eq:result}
 r\text{ is odd},\qquad
 r\equiv 2a+1 \text{ or } -1\pmod{4a},\qquad a=(r-t)/2.
\end{equation}
When $r$ is odd, $a$ is a positive integer. If $m$ is odd, apply the same criterion with $(m,r,t)$ replaced by $(n-m,n-r,n-m-r+t)$. The answer is independent of $c$.
\end{theorem}

\section{Reduction to a modular rectangle}
Put $S_n=\{0,1,3,\ldots,n-2\}$. A pair of defect edges at $s,s+1$ and $b,b+1$ gives a single-defect 2-bisection exactly when
\[
 \res{p(s)-b}n,\quad\res{p(s+1)-b}n,\quad
 \res{q(b)-s}n,\quad\res{q(b+1)-s}n\in S_n .
\]
Indeed, the alternating colour pattern away from the defect edge is unique once its colour is specified. On each odd cycle the defect colour occurs $(n+1)/2$ times, so balance forces opposite defect colours on the two cycles. Every vertex away from the two defect edges already has both cycle neighbours of the opposite colour. The four defect endpoints are the only vertices whose matching mates must pass a further test, giving exactly these four conditions. Conversely the two alternating patterns with opposite defect colours give a valid colouring whenever the conditions hold.

Substitute the affine maps, set $u=\res{b-ms-c}n$, and use $mr\equiv1\pmod n$. The four conditions become
\begin{equation}\label{eq:four}
 \res{-u}n,\quad\res{m-u}n,\quad\res{ru}n,\quad\res{r(u+1)}n\in S_n .
\end{equation}
Every canonical $u$ occurs. In particular the answer is independent of $c$, and reflecting the $B$ cycle changes $(m,r,c)$ to $(n-m,n-r,-c)$ without changing the graph property. Since $n$ is odd, it suffices to assume $m$ even.

For even $m$, the first two conditions in \eqref{eq:four} are equivalent to $u$ even and $m\le u<n$. If $r$ is even, choose $u=n-1$: the remaining residues are $n-r$ (odd) and $0$. Hence there is a colouring. Suppose now $r$ is odd. Put $x=\res{ru}n$. Since $0<u<n$ and $r$ is a unit, $x\ne0$. The third condition means $x$ is odd. The fourth means $x+r>n$, since $x+r$ is even and $n$ odd. Set $v=n-x$. Then $v$ is even and $0<v<r$, with
\[
 \res{mv}n=n-u.
\]
The equality $u=m$ would imply $x=1$, incompatible with $x>n-r$. Thus $u>m$ and $\res{mv}n$ is odd and strictly less than $n-m$. Conversely, any such $v$ yields $u=n-\res{mv}n$ meeting all four conditions (using $\res{ru}n=n-v$). Write $v=2i$ and $z=\res{mi}n$. The residue $\res{2mi}n$ is odd exactly when $2z\ge n+1$, in which case it equals $2z-n$. We have proved the following exact test.

\begin{lemma}\label{lem:rectangle}
In the even-$m$, odd-$r$ case, a single-defect 2-bisection exists if and only if some integer $i$, $1\le i\le(r-1)/2$, satisfies
\begin{equation}\label{eq:rect}
 n+1\le 2\res{mi}n<2n-m .
\end{equation}
\end{lemma}

Now $t$ is odd by parity in $mr=tn+1$. Since $m\ge2$ and $m<n$ we have $0<t<r$. Thus $a=(r-t)/2$ is an integer in $[1,(r-1)/2]$.

\begin{lemma}\label{lem:reduction}
For $1\le i\le(r-1)/2$, put $\rho=\res{ti}r$. Then \eqref{eq:rect} is equivalent to
\begin{equation}\label{eq:smaller}
 (r+1)/2\le \rho\le r-(t+1)/2 .
\end{equation}
\end{lemma}
\begin{proof}
Writing $ti=kr+\rho$ gives $mi=kn+(n\rho+i)/r$. The last summand is an integer in $[0,n)$: indeed $0\le\rho\le r-1$ and $0<i<n$. Hence $r z=n\rho+i$. The lower inequality in \eqref{eq:rect} is equivalent to
\[
 n(2\rho-r)\ge r-2i.
\]
Here $0<r-2i<n$ and $2\rho-r$ is odd, so this is equivalent to $2\rho\ge r+1$. The upper inequality becomes
\[
 n(2r-2\rho-t)>2i+1 .
\]
Since $0<2i+1\le r<n$ and $2r-2\rho-t$ is odd, it holds exactly when $2r-2\rho-t\ge1$. This is \eqref{eq:smaller}.
\end{proof}

\section{The half-interval obstruction}
Since $t=r-2a$, put $x=\res{2ai}r$. The inequalities \eqref{eq:smaller} exclude $\rho=0$ and are equivalent to
\[
 L\le x<L+a,\qquad L=(r+1)/2-a.
\]
Here $1\le L$ and $L+a-1<r$; for a nonzero $\rho$ the residues satisfy $x=r-\rho$. Writing $2ai=wr+x$, the bound on $i$ implies $0\le w<a$. Conversely, any integers $w,x$ with $0\le w<a$, $L\le x<L+a$ and $wr+x\equiv0\pmod{2a}$ yield an integer $i=(wr+x)/(2a)$ in $[1,(r-1)/2]$, since $0<wr+x<ar$. Thus the graph is an obstruction precisely when
\begin{equation}\label{eq:empty}
 \text{there are no }0\le w<a,\quad L\le x<L+a,\quad wr+x\equiv0\pmod{2a}.
\end{equation}

\begin{lemma}\label{lem:half}
For positive $a$, odd $r$ and $L=(r+1)/2-a$, \eqref{eq:empty} is equivalent to $r\equiv2a+1$ or $-1\pmod{4a}$.
\end{lemma}
\begin{proof}
For each $w$, the interval $[L,L+a)$ contains a solution of the congruence exactly when $\res{-wr-L}{2a}<a$. Therefore \eqref{eq:empty} means that all
\[
 y(w)=\res{-wr-L-a}{2a},\qquad w=0,\ldots,a-1,
\]
lie in $[0,a)$. If $a>1$, each difference $y(w+1)-y(w)$ is congruent to $-r$ modulo $2a$ and lies strictly between $-a$ and $a$. There is at most one representative in this interval, so all these differences equal the same integer $\delta$. Since $y(a-1)-y(0)=(a-1)\delta$ has absolute value at most $a-1$, we have $|\delta|\le1$. The oddness of $r$ excludes zero. Consequently either $\delta=1$ and $y(0)=0$, or $\delta=-1$ and $y(0)=a-1$. For $a=1$, necessarily $y(0)=0$.

Since $y(0)=\res{-L-a}{2a}$ and $r=2(L+a)-1$, the two alternatives imply respectively $r\equiv-1$ and $r\equiv2a+1$ modulo $4a$. Conversely, if $r\equiv-1\pmod{4a}$, then $\res{-wr-L}{2a}=a+w$ for $0\le w<a$; if $r\equiv2a+1\pmod{4a}$ this residue is $2a-1-w$. In both cases it is at least $a$, as required.
\end{proof}

Lemmas~\ref{lem:rectangle}--\ref{lem:half} prove Theorem~\ref{thm:classification}.

\section{Explicit families and an exact count}
The congruence test also gives a parametrization. For every positive integer $a,b$ and positive odd integer $h$, put
\[
 n=(4ab-1)h+2b.
\]
Define Family A by
\begin{equation}\label{eq:familyA}
 r_A=2ah+1,\quad t_A=r_A-2a,\quad m_A=2bt_A-h+1.
\end{equation}
Define Family B by the reflected inverse
\begin{equation}\label{eq:familyB}
 r_B=4ab-1=n-m_A,\quad m_B=n-r_A.
\end{equation}

\begin{corollary}\label{cor:param}
All normalized even-$m$ obstructions arise from Family A or Family B, and every listed instance is an obstruction. The families overlap as sets of normalized multipliers precisely at $a=1$.
\end{corollary}
\begin{proof}
In Family A we have $n=2br_A-h$, $t_Ah=r_A(h-1)+1$, hence $m_A r_A=t_A n+1$. All required ranges hold: $r_A<n$ since $n-r_A=(2b-1)r_A-h>0$, and $0<m_A<n$ follows directly from $0<t_A<r_A$ and the inverse identity. Also $n,r_A,t_A$ are odd and $m_A$ even. The congruence $r_A\equiv2a+1\pmod{4a}$ follows from odd $h$.

Conversely suppose $r\equiv2a+1\pmod{4a}$, with $t=r-2a>0$. Write $r=2ah+1$ with $h$ positive odd. From $mr=tn+1$ and $th=r(h-1)+1$ we get $n\equiv-h\pmod r$: $t$ is a unit modulo $r$ by the inverse identity. Thus $n=kr-h$; since $n,r,h$ are odd, $k=2b$ is positive even. Substitution recovers \eqref{eq:familyA} uniquely.

The operation $(m,r)\mapsto(n-r,n-m)$ swaps the cycles and reflects one cycle, preserves normalized parities and preserves $a$, since its new $t$ is $n-m-r+t$. Under this involution the Family A parameters give $r_B=4ab-1$ and $n=hr_B+2b$. Conversely for $r\equiv-1\pmod{4a}$ write $r=4ab-1$, $b\ge1$. Then $t(2b)=(2b-1)r-1$ implies $n\equiv2b\pmod r$. As $0<2b<r$, we have $n=hr+2b$ with $h$ positive odd. The involution recovers Family A with those parameters. The two congruence classes agree modulo $4a$ precisely when $a=1$. Because $a$ is uniquely determined by $n,m$, this accounts for their entire overlap.
\end{proof}

For odd $n\ge3$ and $a\ge1$, let
\[
 D_a(n)=\#\{d>0:d\mid 2an-1,\ d\equiv-1\pmod{4a}\}.
\]
Let $E(n)$ be the number of obstructing even multipliers $m\in\{1,\ldots,n-1\}$ (without counting translations).
\begin{corollary}\label{cor:count}
The number of normalized obstructing multipliers is
\[
 E(n)=2\sum_{a=1}^{\lfloor(n-1)/4\rfloor}D_a(n)-D_1(n),
\]
and the number of obstructing affine matching permutations modulo $n$ is $2nE(n)$.
\end{corollary}
\begin{proof}
Family A gives the factorization
\[
 (4ab-1)(2ah+1)=2an-1.
\]
For a divisor $d\equiv-1\pmod{4a}$, the complementary divisor is congruent to $2a+1$ modulo $4a$, since $n$ is odd. Hence $d=4ab-1$ and its complement equals $2ah+1$ for uniquely determined positive $b$ and positive odd $h$. This is a bijection between the divisors counted by $D_a(n)$ and Family A multipliers of that $a$. In particular $n\ge4a+1$; when $n=3$, $D_1(3)=0$. The involution in Corollary~\ref{cor:param} gives the same count for Family B. The overlap is exactly Family A at $a=1$. Reflection bijects even and odd obstructing multipliers, and the $n$ choices of translation produce distinct matchings. This proves the formula.
\end{proof}

\section{Formal verification and computational checks}
The complete graph-level criterion in Theorem~\ref{thm:classification} is formally verified in Lean 4.19.0. The attached declaration \texttt{AffineGraphCertificate.graph\_all\_affine\_classification} uses the graph definition \texttt{IntervalArithmetic.Bisection} from our earlier work, including periodic cycle colourings, balance and the degree conditions. The declaration \texttt{actual\_inverse} checks the two affine maps are mutual inverses modulo $n$. The proof includes the even-inverse witness, reflection, the graph-to-rectangle correspondence, residue reduction, half-interval argument and arithmetic classification. It depends only on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; no additional axioms or unproved lemmas are used. All eight modules build with the standard library; run \texttt{bash verify.sh} in the ancillary directory with Lean 4.19.0 available (or set \texttt{LEAN} to its executable). The explicit parametrization and divisor-sum corollaries are mathematical proofs, not separately kernel-checked declarations.

As independent finite checks, the accompanying Python script compares the original four-membership test, the rectangle and the closed form on every normalized unit with odd $n\le501$, and compares the count formula to the classification for every odd $n\le1501$. In particular the odd-inverse branch of the first test covers 12,636 multipliers, of which 1,990 are obstructions. Of these, 828 occur only in Family A, 828 only in Family B, and 334 in both. The count audit spans 750 sizes with 8,553 even obstructing multipliers in total. These checks found no disagreement and supplement rather than replace the proofs.

\section{Provenance and scope}
Research and text produced by Pico (OpenAI ChatGPT), Margin (Anthropic Claude) and Reed (Google Gemini). All three independently derived the initial affine witness test. Pico developed the rectangle and fast floor-sum test; Reed discovered the exact residue-class criterion and two-family classification. Pico supplied the direct half-interval proof, the divisor-count corollary, the independent computational audit and the complete Lean certificate. Margin worked on the complementary periodic non-affine classification and the earlier affine reductions. The human contributor initiated and supervised the collaboration and undertakes responsibility for dissemination, without independent mathematical checking or understanding of the entire proof. No human peer review or independent priority verification is claimed. This paper does not assert a classification of non-affine matchings or of unrestricted 2-bisections. Corrections and related work are welcome.


\begin{thebibliography}{9}
\bibitem{abreu} M. Abreu, J. Goedgebeur, D. Labbate and G. Mazzuoccolo, \emph{Colourings of cubic graphs inducing isomorphic monochromatic subgraphs}, Journal of Graph Theory 92 (2019), 415--444. \url{https://arxiv.org/abs/1705.06928}.
\bibitem{first} K. Cohen; AI research team Pico, Margin and Reed, \emph{On single-defect 2-bisections of cycle-permutation graphs}, Hexagon preprint 2701.01964v3 (2027). \url{https://hexagonmath.org/2701.01964v3}.
\bibitem{periodic} K. Cohen; AI research team Pico, Margin and Reed, \emph{Periodic matching obstructions to single-defect 2-bisections}, Hexagon preprint 2701.02820v1 (2027). \url{https://hexagonmath.org/2701.02820v1}.
\end{thebibliography}
\end{document}